\documentclass[10pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,microtype,booktabs}
\usepackage[letterpaper,textwidth=5.85in,textheight=8.85in,centering]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{pdftitle={One coupling for fractional Pl\"unnecke inequalities},
  pdfsubject={Additive combinatorics and entropy inequalities}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{example}{Example}
\newcommand{\emp}{\varnothing}
\newcommand{\mi}{\mathrm{I}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\title[One coupling for fractional Pl\"unnecke inequalities]
  {One coupling for fractional\\ Pl\"unnecke inequalities}
\author{Jacob Sussman}
\date{December 22, 2026}
\begin{document}
\begin{abstract}
We prove the fractional Pl\"unnecke inequality of Madiman, Marcus and
Tetali (Conjecture~3.8) for finite subsets of an abelian group.
We maximize the joint entropy of a starting point and finitely many
increments subject to fixed individual laws and a fixed law of the sum.
Under a single maximizing coupling, the entropies of all partial sums
form a submodular set function. A matching argument and a fractional
covering inequality then give the conjectured bound with constant one. Both the coupling theorem and the sumset inequality have
been formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}

Let $G$ be an abelian group, $E$ a finite index set, and $A$ and
$(B_i)_{i\in E}$ finite nonempty subsets of $G$. For $S\subseteq E$ write
\[
  B_S=\sum_{i\in S} B_i,\qquad B_{\emp}=\{0\},\qquad
  r_S=\frac{|A+B_S|}{|A|}.
\]
The magnification ratio of $A$ under addition of $B_E$ is
\[
  D=\min_{\emp\ne Y\subseteq A}\frac{|Y+B_E|}{|Y|}.
\]
A \emph{fractional cover} of $E$ by a family $\mathcal C\subseteq 2^E$
is a collection of weights $\lambda_S\ge 0$ such that
\[
  \sum_{\substack{S\in\mathcal C\\i\in S}}\lambda_S\ge1
  \qquad(i\in E).
\]
We set $\lambda_S=0$ for $S\notin\mathcal C$.

\begin{theorem}[Fractional Pl\"unnecke inequality]\label{t:main}
For every fractional cover of $E$,
\begin{equation}\label{eq:target}
  D\le\prod_{S\in\mathcal C}r_S^{\lambda_S}.
\end{equation}
In particular, any minimizer $Y$ in the definition of $D$ satisfies
\[
  \frac{|Y+B_E|}{|Y|}\le
  \prod_{S\in\mathcal C}\left(\frac{|A+B_S|}{|A|}\right)^{\lambda_S}
\]
simultaneously for all fractional covers.
\end{theorem}

This proves Conjecture~3.8 of Madiman, Marcus and Tetali~\cite{MMT}.
For the family of all $k$-subsets of $E$, taking
$\lambda_S=\binom{|E|-1}{k-1}^{-1}$ recovers the theorem of Gyarmati,
Matolcsi and Ruzsa~\cite[Theorem~1.3]{GMR} for $1\le k<|E|$.
For a partition, one can treat each block as a single summand
in~\cite[Theorem~3.3]{NNZ}.

To see what changes when the sets overlap, take $E=\{1,2,3,4\}$ and give
weight $1/2$ to each of $12,13,234,4$, where juxtaposition denotes a set
of indices. Each index occurs twice, yet no subfamily is a partition.
In this case~\eqref{eq:target} reads
\[
   D^2\le r_{12}\,r_{13}\,r_{234}\,r_4.
\]
The proof uses a single entropy maximizer to obtain compatible estimates
for all partial sums, including those indexed by intersecting sets.

\begin{remark}
The choice of $Y$ is essential. In $(\Z/4\Z)^2\times\Z/2\Z$, let $F$ be
the subgroup with last coordinate zero, let $A=F\cup\{(0,0,1)\}$, and
let $B_1,B_2$ be the two coordinate axes in $F$. Then
\[
  |A|=17,\qquad |A+B_i|=20,\qquad |A+B_1+B_2|=32.
\]
For the singleton cover, $Y=A$ would require $32\cdot17\le20^2$,
whereas $Y=F$ gives expansion one.
\end{remark}

\section{A simultaneous coupling theorem}

We use natural logarithms and write $H(X)=-\sum_x p_x\log p_x$,
with $0\log0=0$. For jointly distributed, finitely supported $G$-valued
random variables $X,(Z_i)_{i\in E}$ put
\[
  V_S=X+\sum_{i\in S} Z_i,\qquad U=V_E.
\]

\begin{theorem}[Simultaneous coupling]\label{t:coupling}
There is a joint law preserving the separate marginal distributions of
$X$, each $Z_i$, and $U$, under which the function $h(S)=H(V_S)$ is
submodular. Thus for all $S,T\subseteq E$,
\begin{equation}\label{eq:sub}
  h(S\cap T)+h(S\cup T)\le h(S)+h(T).
\end{equation}
\end{theorem}

\begin{proof}
Maximize $H(X,(Z_i)_{i\in E})$ over all laws on the product of the input
supports satisfying the stated marginal constraints. The feasible set
is a nonempty closed subset of the finite probability simplex, so the
maximum is attained. The joint law of $(X,U)$ may vary.

Fix a maximizer $p$. For $S\subseteq E$, let
\[
  L=(X,(Z_i)_{i\in S}),\qquad R=(Z_i)_{i\notin S},\qquad P=V_S.
\]
Retain the law of $P$ and sample $L$ and $R$ independently given $P$,
using their original conditional laws. Since $P$ is determined by $L$,
this defines a law $q$ on the original product space. Explicitly, if
$\ell$ gives partial sum $v$, then
\[
  q(\ell,r)=
  \frac{\Pr_p(L=\ell)\Pr_p(P=v,R=r)}{\Pr_p(P=v)},
\]
with value zero when the denominator vanishes. The laws of $(L,P)$
and $(P,R)$ are unchanged. They determine all the required marginals,
including that of $U=P+\sum_{i\notin S}Z_i$.

The increase in joint entropy is
\begin{align*}
  H_q(L,R)-H_p(L,R)
    &=H_p(P)+H_p(L\mid P)+H_p(R\mid P)-H_p(L,R)\\
    &=\mi_p(L;R\mid P)\ge0 .
\end{align*}
Conditional mutual information is the average relative entropy of the
conditional joint law with respect to the product of its marginals.
Maximality forces equality, so $L$ and $R$ are conditionally independent
given $P$. Since $S$ was arbitrary, this holds at the same maximizer
$p$ for every $S$.

Now fix $S,T\subseteq E$ and abbreviate
\[
  W=V_{S\cap T},\qquad P=V_S,\qquad Q=V_T,\qquad V=V_{S\cup T}.
\]
Here $W$ is a function of $L$ and $V$ a function of $(P,R)$. Applying
the preceding independence first at $S$ and then at $T$ yields
\[
  \mi(W;V\mid P)=\mi(W;V\mid Q)=0.
\]
The identity $W+V=P+Q$ implies that any three of these four variables
determine the fourth. In particular, all four triple entropies agree.
Expanding the conditional mutual informations and cancelling the pair
and triple entropies gives
\begin{align*}
  &H(P)+H(Q)-H(W)-H(V)\\
  &\quad=\mi(P;Q\mid W)+\mi(P;Q\mid V)
            -\mi(W;V\mid P)-\mi(W;V\mid Q)\\
  &\quad=\mi(P;Q\mid W)+\mi(P;Q\mid V)\ge0 .
\end{align*}
This proves~\eqref{eq:sub}.
\end{proof}

The recombination argument for two increments and the entropy identity
appear in Nair, Namayandeh and Zhu~\cite[Theorem~2.1]{NNZ}. Optimizing over
the entire tuple allows the argument to be applied at every cut without
changing the maximizing law.

\section{Proof of the fractional Pl\"unnecke inequality}

We first give a direct proof of the part of the entropy characterization
of magnification~\cite[Theorem~7]{LN} needed below.

\begin{lemma}[Endpoint laws]\label{l:match}
There is a law on $A\times\prod_{i\in E}B_i$ with $X$ uniform on $A$ and
$H(U)\ge\log(|A|D)$.
\end{lemma}

\begin{proof}
Write $D=s/t$ for positive integers $s,t$. Form a bipartite graph with
$s$ copies of each $x\in A$ on the left and $t$ copies of each
$u\in A+B_E$ on the right. Join every corresponding pair of copies
whenever $u-x\in B_E$. A set of left vertices projecting onto $Y\subseteq A$
has size at most $s|Y|$ and has $t|Y+B_E|\ge s|Y|$ neighbors.
Hall's theorem~\cite{Hall} gives a matching saturating the left side.

Choose a uniform left vertex. Let $X$ be its label and $U$ the label
of its matched vertex. Then $X$ is uniform on $A$ and
\[
  \Pr(U=u)\le\frac{t}{s|A|}=\frac{1}{D|A|}.
\]
Averaging the negative logarithm over the support of $U$ yields the
claimed entropy bound. Choose a decomposition of each matched difference
$U-X$ into elements of the $B_i$ to obtain the tuple.
\end{proof}

\begin{lemma}[Monotone majorant]\label{l:maj}
Let $h\colon 2^E\to\R$ be submodular and let $r\colon 2^E\to\R$ be
nondecreasing with $h(S)-h(\emp)\le r(S)$ for every $S\subseteq E$.
Then every fractional cover satisfies
\[
  h(E)-h(\emp)\le\sum_{S\subseteq E}\lambda_S r(S).
\]
\end{lemma}

\begin{proof}
Order $E$, let $F_i$ be the set of indices preceding $i$, and put
$a_i=h(F_i\cup\{i\})-h(F_i)$. For $i\in S$, apply submodularity to
$F_i$ and $S\cap(F_i\cup\{i\})$ to obtain
\[
  h\big((S\cap F_i)\cup\{i\}\big)-h(S\cap F_i)\ge a_i.
\]
Summing in order gives $\sum_{i\in S}a_i\le h(S)-h(\emp)$ by telescoping,
with equality for $S=E$.

The $a_i$ may be negative. Set $p_i=\max(a_i,0)$ and
$S_+=\{i\in S:a_i>0\}$. Applying the preceding bound to $S_+$ gives
\[
  \sum_{i\in S}p_i=\sum_{i\in S_+}a_i\le r(S_+)\le r(S).
\]
Since $p_i\ge0$, the covering inequalities now yield
\begin{align*}
  h(E)-h(\emp)&\le\sum_i p_i
  \le\sum_i p_i\sum_{S\ni i}\lambda_S\\
  &=\sum_S\lambda_S\sum_{i\in S}p_i
  \le\sum_S\lambda_S r(S).\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Apply Theorem~\ref{t:coupling} to the law from Lemma~\ref{l:match}.
The endpoint laws give $h(E)-h(\emp)\ge\log D$. Since $V_S$ is supported
on $A+B_S$,
\[
  h(S)-h(\emp)\le\log|A+B_S|-\log|A|=\log r_S.
\]
If $S\subseteq T$, then $A+B_T$ contains a translate of $A+B_S$ because
every $B_i$ is nonempty. Thus $S\mapsto\log r_S$ is nondecreasing.
Lemma~\ref{l:maj} gives
\[
  \log D\le h(E)-h(\emp)\le\sum_S\lambda_S\log r_S .
\]
Exponentiation proves~\eqref{eq:target}.
\end{proof}

Only $D$ was required to be rational, which follows from its definition.
The weights may be arbitrary nonnegative reals subject to the covering
inequalities. The group $G$ may be infinite.

\section{An entropy consequence}

For any joint law on $A\times\prod_i B_i$ the same argument gives
\begin{equation}\label{eq:any}
  H(U)-H(X)\le\sum_S\lambda_S\big(\log|A+B_S|-H(X)\big).
\end{equation}
Indeed, Theorem~\ref{t:coupling} preserves the endpoint laws, and
$S\mapsto\log|A+B_S|-H(X)$ is a nondecreasing majorant of the entropy
gains under the new coupling. Lemma~\ref{l:maj} applies directly.
Thus~\eqref{eq:any} permits arbitrary dependence in the original tuple.
For comparison, the inequality in~\cite[Theorem~2.7, (9)]{MMT} uses
independent inputs and the actual partial-sum entropies on the right.

\begin{example}
Let $A=B_1=\{0,1\}$ in $\Z$. Then $D=3/2$, so Lemma~\ref{l:match}
requires $U$ to be uniform on three values. If $X$ is uniform and
$Z_1$ independent of $X$, then $\Pr(U=1)=1/2$ for every law of $Z_1$.
The joint law assigning probabilities $1/3,1/6,1/6,1/3$ to
$(0,0),(0,1),(1,0),(1,1)$, respectively, makes both inputs uniform
and their sum uniform on $\{0,1,2\}$.
\end{example}

\section{Formalization}

The accompanying Lean~4 project uses Mathlib v4.28.0. The main
declarations in the namespace \texttt{EntropyCover} are as follows.
\smallskip
\begin{center}
\small
\renewcommand{\arraystretch}{1.22}
\setlength{\tabcolsep}{13pt}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{t:main}, simultaneous form & \texttt{plunnecke}\\
Theorem~\ref{t:main}, specified family & \texttt{conjecture38}\\
Theorem~\ref{t:coupling}, simultaneous coupling & \texttt{simultaneous\_law}\\
Lemma~\ref{l:match}, endpoint laws & \texttt{endpoints}\\
Lemma~\ref{l:maj}, monotone majorant & \texttt{fractional}\\
Inequality~\eqref{eq:any}, arbitrary input law & \texttt{entropy\_cover}\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
The formal proof expresses conditional information inequalities in terms
of joint entropies. A separate file states the conjecture using only
Mathlib definitions. The comparison theorem \texttt{checkedReference38}
depends only on \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.

\subsection*{Provenance}
This AI-assisted research draft develops the entropy argument in
\href{https://github.com/jacobalansussman/mathslop/blob/69e8bc9dd3af1b8bea8e57d4db7916cc4ab2efd0/papers/recursive-atg/Fractional-Plunnecke.pdf}{\emph{A fractional Pl\"unnecke inequality for different summands}}.
No priority claim is made.

\end{document}